%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Supersingular double covers of genus three branched at two points},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\A}{\mathcal A}

\newcommand{\OO}{\mathcal O}
\newcommand{\FF}{\mathbf F}
\newcommand{\CC}{\mathbf C}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\PP}{\mathbf P}
\newcommand{\Z}{\mathbf Z}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Prym}{Prym}
\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\LG}{LG}
\DeclareMathOperator{\Sp}{Sp}

\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Aut}{Aut}

\allowdisplaybreaks[2]

\title{Supersingular double covers of genus three\\branched at two points}
\author{Christopher D. Long}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
For all sufficiently large primes \(p\), we propose a proof that
there are at least \(c p^8\) isomorphism classes of smooth
supersingular curves of genus six over \(\overline{\FF}_p\)
admitting a degree-two map to a smooth curve of genus three.
There are two distinct branch points. This gives the large-prime case of a
conjecture of Booher and Pries. We intersect a family of Kummer threefolds with a
surface of theta nulls in projective seven-space. A converse to
the ramified Schottky--Jung construction identifies the useful
intersection points. We bound multiplicities by combining
Ax--Schanuel with the tangent planes of the Li--Oort surfaces.
For the quantitative result we also treat their contracted
sections by a calculation on a Hermitian plane curve.
\end{abstract}

\section{The question and the count}

Call an abelian variety supersingular if it is isogenous over the
algebraic closure to a power of a supersingular elliptic curve.
It is superspecial if it is isomorphic, without its polarization,
to a product of supersingular elliptic curves. We call a curve
supersingular if its Jacobian is supersingular. Throughout,
isomorphisms of polarized abelian varieties respect the polarization.

Booher and Pries \cite[Conjecture 5.10]{BP} ask for a double cover
of a genus-three curve branched at two points whose source is
supersingular, in each odd characteristic. The dimension count
is exact. The moduli space of covers has dimension eight, and
the two supersingularity conditions, on the base Jacobian and the
principally polarized Prym, each have codimension four in the moduli
of principally polarized abelian threefolds. The difficulty is
that products and collisions of branch points contribute to a
compactified intersection.

\begin{theorem}\label{thm:main}
There are absolute constants \(c>0\) and \(p_0\) with the following
property. For every prime \(p>p_0\) there are at least \(c p^8\)
pairwise nonisomorphic smooth projective supersingular curves \(Y\)
of genus six over \(k=\overline{\FF}_p\) admitting a degree-two map
to a smooth curve \(X\) of genus three. Each such map has exactly
two branch points.
\end{theorem}

We give no numerical bound for \(p_0\). In particular the theorem
leaves a possible finite set of exceptions to the conjecture. It is
a result about a prescribed involution. Ray \cite[Theorem 1.1]{Ray}
gives existence in genera five and six in all characteristics
without prescribing a map. Two related genus-five results concern
a double cover of a prescribed supersingular elliptic curve
\cite[Theorem 1.1]{Kudo} and an \'etale double cover of a genus-three
curve \cite[Theorem 1]{Long}. Neither result on genus five enters
the proof here. The existence problem for arbitrary genus remains
outside the scope of this argument.

Here is a second statement which does not require our calculation
of multiplicities at a contracted section. For a principally polarized
superspecial threefold \(J\) let \(S_J\) be its Li--Oort surface and
\(V_J\) its image in \(\A_3\), as recalled in
Section~\ref{sec:surfaces}. We use one index for each polarized
isomorphism class.

\begin{theorem}\label{thm:pairs}
Among the \(\asymp p^{12}\) ordered pairs \(J,K\), all but
\(O(p^{11})\) admit a smooth double cover as in Theorem~\ref{thm:main}
with \(\Jac X\in V_J\) and \(\Prym(Y/X)\in V_K\).
\end{theorem}

We use second-order theta coordinates \(\kappa_A\) on a principally
polarized threefold \(A\), with theta null \(\vartheta(A)=\kappa_A(0)\).
For each ordered pair we study
\begin{equation}\label{eq:target}
           \kappa_A(z)=\vartheta(B),
     \qquad A\in V_J,\quad B\in V_K,\quad z\in A .
\end{equation}
The total intersection number is \(120(p-1)^4(p+1)^2\) per pair.
Over all pairs this gives order \(p^{18}\). We show that outside
\(O(p^{11})\) exceptional pairs the unwanted points contribute
only \(O(p^{17})\) in total. The proof uses the finite-order
period method of Urbanik and Yang \cite{UY}. Here we retain the
tangent directions in the exceptional set. This lets us retain points on special
subvarieties when estimating the boundary contribution.

We first prove Theorem~\ref{thm:pairs}. To count distinct curves we
need to control the multiplicities also at useful points. At the vertex
of a contracted surface we compare with a one-dimensional complete
intersection by lifting from the Hermitian cone. This gives the extra
estimate used for Theorem~\ref{thm:main}.

All implied constants are absolute. Fixed levels and fixed
characteristic-zero data may enter the constants. We increase a
finite set of excluded rational primes as needed.

\input{theta}
\input{degrees}
\input{periods}
\input{surfaces}
\input{discard}
\input{pairs}
\input{vertex}
\input{count}

\input{references}
\end{document}

%% file: theta.tex
\section{Kummer threefolds and the Satake hypersurface}
\label{sec:theta}

We work first over \(\CC\). Use a fixed full symplectic level \(N\)
divisible by eight, with a fixed primitive root of unity. Denote the
fine moduli space of principally polarized abelian threefolds with
this level by \(U\), and its universal abelian scheme by
\(\pi:\mathcal X\to U\). The Kummer map to \(\PP^7\) uses the complete
linear system of twice a symmetric theta divisor. The line bundle
is independent of the symmetric representative. It is ample and
globally generated, so the map on each fibre is finite.

\paragraph{The coordinates.}
In a period matrix \(\tau\) the eight functions are
\[
 \Theta_\sigma(\tau,z)=
 \sum_{m\in\Z^3}
 \exp\!\left(2\pi i\big((m+\sigma/2)^t\tau(m+\sigma/2)
                      +2(m+\sigma/2)^t z\big)\right),
 \qquad \sigma\in\FF_2^3 .
\]
The translations by two-torsion act by the projective group \(H\)
of shifts and signs on the indices. We recall three facts, with
references to fix the levels.
\begin{enumerate}
\item Changing the symplectic basis realizes the full projective
normalizer of \(H\). The projective frame descends to level \(N\).
Indeed, the theta transformation formula gives a projective action
trivial on \(\Gamma_3(2,4)\). It induces \(\Sp_6(\FF_2)\) on \(H\),
and the level-two subgroup gives all of \(H\), by the diagonal
signs from \(\tau\mapsto\tau+2D\) and their Fourier conjugates.
The centralizer in the projective group is \(H\) itself. A lift
of a centralizing element commutes up to a character, which can
be removed by a translation by nondegeneracy of the commutator.
Then use irreducibility of the shift and sign representation.
Conversely a normalizing transformation preserves the commutator
pairing and so induces a symplectic automorphism of \(H\).
These observations prove the normalizer assertion.
See \cite[\S\S1.5--1.6 and Appendix B]{DG} and
\cite[\S\S2--3]{RSSS}.
\item The theta null map \(\vartheta\) embeds the Satake
compactification at level \((2,4)\) as a hypersurface
\(S\subset\PP^7\) of degree 16. It is smooth at every
indecomposable abelian value. The decomposable values lie in the
union of the translates of the Segre variety \(\PP^1\times\PP^3\)
under the normalizer. Every abelian value in this union is
decomposable. See \cite[Propositions 3.1--3.2 and the discussion
of (3.3)]{RSSS}, \cite[\S1 and Theorem 3.3]{Fr},
\cite[pp.~5--6]{Ritz} and \cite[Theorem 2.8 and \S6]{Runge}.
\item The derivative of the projective theta null map in period
coordinates has rank six at an indecomposable abelian value.
In fact the only stabilizers in \(\Gamma_3(2,4)\) there are
\(\pm1\). An automorphism trivial on two-torsion has square
congruent to the identity modulo four on integral homology,
hence square one by torsion freeness at level four. Its two
eigenprojectors are integral and self-adjoint, so a nonscalar
automorphism would give a product. The assertion now follows
from the embedding.
\end{enumerate}
These coordinates are algebraic. One way to see this for the whole
Kummer family is to take projective frames carrying the labelled
two-torsion action to the standard one. They form a finite \'etale
torsor in characteristic zero, by the centralizer calculation
and the theta representation. The analytic section supplied by the
level structure is algebraic by the equivalence for finite \'etale
covers. It is defined over a number field, since a section amounts
to a union of degree-one components. Thus the frames and the
maps
\[
 \kappa:\mathcal X\longrightarrow\PP^7,\qquad
 \vartheta:U\longrightarrow\PP^7
\]
can all be spread out. We return to positive characteristic at the
end of this section.

\begin{lemma}\label{lem:fay}
Suppose \(X\) is a smooth curve of genus three, \(A=\Jac X\),
\(P,Q\in X\) are distinct, and \(4z=P-Q\) on \(A\).
There is a connected double cover \(Y\to X\) branched at \(P,Q\)
such that \(\kappa_A(z)\) is a theta null of its Prym with a
suitable level structure.
\end{lemma}
\begin{proof}
Write line bundles additively and use the cover determined by
\(\delta=P-2z\), for which \(2\delta=P+Q\).
Apply Fay's identity in \cite[\S5, Corollary 4, p.~340]{Mum}
at the ramification point above \(P\). It identifies the Kummer
image of a half of zero on the Prym with the Kummer image on \(A\)
of a half of \(P-\delta\). The projective isomorphism in that
identity intertwines the two-torsion actions, by its construction
from the polarization isogeny in \cite[\S4]{Mum}. The choices
of halves differ by two-torsion. In our frames all three changes
of coordinates are in the normalizer of \(H\), and hence can be
absorbed in the level structure on the Prym.
\end{proof}

Let \(\Delta_X\) be the pushforward of \(X\times X\) by the
difference map to \(A\), with its cycle multiplicities.

\begin{lemma}\label{lem:diff}
The divisor \(\Delta_X\) belongs to \(|2\Theta|\) and has
multiplicity exactly four at zero. It is reduced for nonhyperelliptic
\(X\). For hyperelliptic \(X\) it is twice a symmetric theta divisor.
\end{lemma}
\begin{proof}
Two representations of a nonzero difference give linearly
equivalent degree-two divisors by cross addition. This proves
generic degree one in the nonhyperelliptic case. For a hyperelliptic
curve, use the involution to identify the difference map with the
degree-two Abel map on ordered pairs translated by the negative
of the hyperelliptic pencil. This pencil is a theta characteristic.

In either case the scheme-theoretic inverse image of the origin
is the diagonal, since the Abel map is an embedding. Lift the
difference map to the blowup of \(A\) at zero. The exceptional
divisor pulls back to the diagonal with multiplicity one.
The induced map from that diagonal to the exceptional plane is
the canonical map, by the differential of the Abel map. Thus the
intersection of the strict transform of the cycle with the
exceptional plane is the pushforward of the canonical map by the
projection formula. It is a plane quartic or twice a conic.
Its degree four is the multiplicity at the origin.

For linear equivalence, the difference cycle is cohomologous to
the addition cycle, since inversion acts trivially on the class
of the curve. The addition cycle has class \(2[\Theta]\).
Symmetry then leaves a possible twist by a point of \(\Pic^0(A)[2]\).
This twist varies as a section of the two-torsion in families of
smooth curves. Indeed on a smooth level base take the proper
pushforward of the relative product cycle to the relative Jacobian.
It is Cartier there and restriction to fibres commutes with this
pushforward by refined intersection \cite[Tags 0FEZ and 0FF7]{Chow}. Subtract the canonical double
theta class. The section vanishes on the hyperelliptic locus by
the description above, so it vanishes everywhere by connectedness
of the moduli of smooth genus-three curves. Equivalently one can
argue on the connected moduli stack, since the difference and
double theta classes are intrinsic.
\end{proof}

The tangent hyperplane to \(S\) gives the classical
\(\Gamma_{00}\) construction of van Geemen and van der Geer
\cite{GG}. See \cite[\S\S3--5, in particular (3) and Lemma 3]{Scor}
for the difference surface in genus three. We need the pullback of
the hypersurface itself, including the multiplicity in the
hyperelliptic case.

\begin{proposition}\label{prop:satake}
For an indecomposable principally polarized complex abelian
threefold \(A=\Jac X\) one has the divisor identity
\begin{equation}\label{eq:satake}
                   \kappa_A^* S=[4]^*\Delta_X .
\end{equation}
\end{proposition}
\begin{proof}
We first check that \(S\) does not contain the entire Kummer
threefold. Let \(G\) be its homogeneous equation and put
\(u=(\Theta_\sigma(\tau,0))_\sigma\). The section
\[
             h(z)=dG_u\big((\Theta_\sigma(\tau,z))_\sigma\big)
\]
is nonzero by smoothness of \(S\) and independence of the eight
functions. It vanishes at zero by homogeneity, and its second
derivatives vanish by the heat equation and \(G(u)=0\).
The value and the six second derivatives impose seven independent
conditions by the derivative assertion above. All sections are even.
By Lemma~\ref{lem:diff}, \(h\) therefore has divisor \(\Delta_X\).

For a column vector \(v\) write \(u_i=\partial_v^i\Theta(\tau,0)\)
using the \(z\)-variable. Differentiating \(G(u)=0\) twice in the
period direction \(vv^t\) and using the heat equation gives
\[
               d^2G_u(u_2,u_2)+dG_u(u_4)=0 .
\]
Indeed the same heat constant occurs twice in each term.
The coefficient of \(s^4\) in \(G(\Theta(\tau,sv))\) is consequently
\[
       \frac1{24}dG_u(u_4)+\frac18 d^2G_u(u_2,u_2)
                    =-\frac1{12}dG_u(u_4).
\]
It is nonzero for some \(v\), by the exact multiplicity of \(h\).

For nonhyperelliptic \(X\), Lemma~\ref{lem:fay} gives containment
of the reduced right side of \eqref{eq:satake} in the left side.
The locus \(4z=0\) is finite and can be omitted when checking
this containment. Both sides have class \(32[\Theta]\). An
effective nonzero difference would have positive degree against
\(\Theta^2\), proving equality. Finally specialize through a smooth
family to a hyperelliptic curve. The left side is a relative
Cartier divisor by the nonvanishing just proved, and the right side
specializes as in Lemma~\ref{lem:diff}. This proves the equality
including multiplicities.
\end{proof}

Let \(W\) denote the closed incidence scheme in \(\mathcal X\times U\)
defined by \(\kappa_A(z)=\vartheta(B)\), with both levels understood.
Write \(W_0\) for its finite image in \(U\times U\), using the
reduced structure when discussing dimensions. Indeed the projection
of \(W\) is proper and has finite fibres by ampleness on \(A\).

\begin{corollary}\label{cor:incidence}
The following assertions hold over \(\CC\) and over algebraic
closures of all sufficiently large prime fields.
\begin{enumerate}
\item If \(A\) is indecomposable and \(4z\ne0\) at a point of
\(W\), the pair \(A,B\) is the base Jacobian and Prym of a
double cover as in Lemma~\ref{lem:fay}. If \(4z=0\), then
\(A\simeq B\) after forgetting the levels.
\item If \(A\) is decomposable, then \(B\) is decomposable.
The locus in \(W_0\) where \(A\) is decomposable has dimension
at most seven.
\item The dimension of \(W_0\) is at most eight. Every fibre
over the first factor has dimension at most three, and every
fibre over the second has dimension at most four.
\end{enumerate}
\end{corollary}
\begin{proof}
Over \(\CC\) every indecomposable principally polarized threefold
is a genus-three Jacobian \cite[p.~6]{Ritz}. Apply \eqref{eq:satake} and
Lemma~\ref{lem:fay}, using injectivity of the theta null map at
level \((2,4)\). If \(4z=0\) and \(2z\ne0\), the point
\(\kappa_A(z)\) is fixed by the nonidentity translation by \(2z\),
because the Kummer map is even. No such translation fixes a theta
null of an abelian variety. Indeed \(\kappa_B(0)=\kappa_B(b)\)
would give \(\Theta_b+\Theta_{-b}=2\Theta\) by Riemann addition,
and for \(2b=0\) this forces \(b=0\) by the principal polarization.
Thus \(2z=0\), and a change of level reduces to \(z=0\).

For a product, the Kummer map is a Segre product in a suitable
frame. The description of the decomposable locus above applies.
We have four parameters for \(A\), three for \(z\), and finitely
many choices for \(B\). More generally the choices of \(B\)
for any \((A,z)\) are finite and \eqref{eq:satake} cuts the
three-dimensional fibre of \(z\)'s to dimension two when \(A\)
is indecomposable. This proves the dimension bounds except for
the fibre with \(B\) fixed.

For that fibre the contribution from product \(A\)'s has dimension
at most four and the contribution from \(4z=0\) is finite. For
the remaining points use the ramified Prym map on the smooth
eight-dimensional moduli of covers. Its codifferential is
\[
 \Sym^2 H^0(X,K_X+\delta)\longrightarrow H^0(X,2K_X+P+Q)
\]
by multiplication \cite[\S1.1]{FNS}. The space of sections being
multiplied has dimension three. After removing base points the
image of the corresponding map to the plane is an integral
nondegenerate curve. At most one independent conic contains it.
Thus the rank is at least five everywhere and the fibre dimension
is at most three. One can take local charts with auxiliary level
to make this differential calculation.

All the asserted properties are constructible in the arithmetic
base. For the first assertion use the image of the finite-type
space of smooth double covers with labelled branch points and
the indicated levels under the Jacobian and Prym maps. These
maps are defined away from two, using half the restricted
polarization for the Prym \cite[\S\S2--3]{Mum}. Forgetting a
fixed level is finite. The product condition is likewise an image
condition, and fibre dimensions are constructible on a finite
stratification. The projected locus of failures misses the generic
point by the complex proof. Chevalley's theorem excludes just
finitely many primes.
\end{proof}

%% file: degrees.tex
\section{Degrees and superspecial points}

Let \(\lambda\) denote the first Chern class of the Hodge bundle.
We work with rational Chow groups in degree calculations.

\begin{lemma}\label{lem:degree}
Take two smooth projective surfaces \(L_1,L_2\) mapping to \(U\)
and put \(D_i=\int_{L_i}\lambda^2/4\). On
\(\mathcal X_{L_1}\times L_2\) the degree of the pullback of the
diagonal class of \(\PP^7\times\PP^7\) under
\((\kappa,\vartheta)\) is \(480D_1D_2\).
\end{lemma}
\begin{proof}
Let \(\mathcal L\) be the rigidified symmetric double theta line
bundle, obtained by restricting the Poincar\'e bundle along the graph
of the principal polarization, and set \(l=c_1(\mathcal L)\).
With \(H_0\) the hyperplane class one has
\[
             \kappa^*H_0=l+\pi^*\vartheta^*H_0 .
\]
Indeed the two bundles on the fibres agree and the difference is
determined at the zero section. By \([2]^*l=4l\) and the projection
formula, \(\pi_*l^i=0\) for \(i\ne3\), while \(\pi_*l^3=2^3\cdot3!=48\).
Grothendieck--Riemann--Roch \cite[Tag 02UO]{Chow} gives
\(c_1(\pi_*\mathcal L)=-4\lambda\), since the relative tangent bundle
is the pullback of the dual Hodge bundle and the higher direct images
vanish \cite[Chapter I, Theorem 11.1]{AV}. The eight coordinates give a frame of
\(\pi_*\mathcal L\otimes\vartheta^*\OO(1)\), whence
\(\vartheta^*H_0=\lambda/2\). Only the term of bidegree \((5,2)\)
in the diagonal class contributes, giving
\(\binom53 48D_1D_2\).
\end{proof}

The next elementary estimate applies to fixed loci and also to
products of moduli spaces. We include the degree argument to
keep control near the boundary of an affine chart.

\begin{lemma}\label{lem:hasse}
Let \(Z\) be a fixed locally closed space of finite type in a
product of copies of \(U\), or equipped with a
quasi-finite map to this product. Work over a localization of
the integers of a number field. Suppose \(\dim Z_\CC\le d\).
For all sufficiently large \(p\), the number of geometric points
of \(Z_k\) with every abelian variety superspecial is \(O_Z(p^d)\).
\end{lemma}
\begin{proof}
We may use finitely many quasi-projective charts. For each
abelian scheme the Frobenius on \(H^1(\OO)\) vanishes precisely
at its superspecial points. Indeed vanishing means that the
conjugate subspace in de Rham cohomology equals the Hodge
subspace, as the former maps to \(H^1(\OO)\) by the linearized
Frobenius on \(H^1(\OO)\). Use \cite[Corollary 6.7]{Og} in
dimension three. Equivalently the \(a\)-number is maximal,
by \cite[Theorem 2]{Oort}, as recalled in
\cite[Proposition 3.16(3)]{KYY}.
Thus take the product of the schemes and test the direct sum.
The simultaneous locus in \(Z_k\) is finite.

Choose a projective compactification \(\bar Z\) and a projective
extension \(f:\bar{\mathcal B}\to\bar Z\) of the family, for
example by taking a closure. Put \(\mathcal Q=R^1 f_*\OO\).
After omitting finitely many primes the reduction of \(\mathcal Q\)
is \(R^1 f_{k,*}\OO\), by generic flatness over the arithmetic
base for the structure sheaf and \(R^2 f_*\OO\), and the exact
sequence of a special fibre. Over \(\bar Z_k\) there is a linearized
absolute Frobenius
\[
               F^*(\mathcal Q_k)\longrightarrow\mathcal Q_k .
\]
This is obtained by raising functions to their \(p\)-th powers
in cohomology on inverse images of open sets. It has the desired
interpretation on \(Z_k\) by cohomology and base change.

Choose a fixed positive twist \(b\) for which
\(\mathcal Q(b)\) and \(\mathcal Q^\vee(b)\) are globally
generated. Pair the Frobenius images of the generators of the
first sheaf with the generators of the second. We obtain sections
of \(\OO(b(p+1))\) on \(\bar Z_k\) whose simultaneous vanishing
on the open detects the required points. Here only generation
over the open, where the sheaf is locally free, is needed.
The degrees of the fibres of \(\bar Z\) are bounded and we can
assume their dimension is at most \(d\). Successively intersect
with general linear combinations of these sections, dropping
components supported in the complement of the open. Each
positive-dimensional component meeting the open can be cut, since
the base locus there is finite. B\'ezout's bound gives \(O_Z(p^d)\).
\end{proof}

We also use the classical mass formula
\cite[Theorem 2.4(1) and Corollary 2.5]{KYY}. For principally polarized superspecial
threefolds it gives
\begin{equation}\label{eq:mass}
       \sum_J \frac1{|\Aut J|}
       =\frac{(p-1)(p^2+1)(p^3-1)}{2^{10}3^4\cdot5\cdot7}
       \asymp p^6 .
\end{equation}
The orders of the polarized automorphism groups are bounded
uniformly, for example by their faithful action on a fixed full
level. Consequently the same order of growth holds without weights.

%% file: periods.tex
\section{A uniform local estimate with the tangent directions retained}
\label{sec:periods}

We describe a finite-order test. Over \(\CC\) trivialize the
symplectic de Rham bundle in a neighbourhood of a point \(A\)
of \(U\) by the Gauss--Manin connection
\cite[Theorem 1]{KO}. Let \(F\) denote the
central Hodge space inside the resulting constant symplectic
six-space \(V\). A Lagrangian complement identifies the nearby
Hodge spaces with graphs of symmetric matrices in
\(\Sym^2 F^\vee=\Sym^2\Lie A\). These are period coordinates, by
the Siegel uniformization and Kodaira--Spencer isomorphism. See
\cite[\S\S1, 3]{MO}.

In the local linear algebra, \(k\) denotes the residue field,
including \(\CC\) during the characteristic-zero argument.
We allow two types of surface germs in the compact dual \(\LG(V)\).
In each case specify also a set of allowed leading terms
\(\mathcal D_A\subset\Sym^2\Lie A\).

\smallskip\noindent
\emph{Type (I).} Take a Lagrangian \(M\subset V\) with
\(\dim(F\cap M)=2\), and a line \(L\subset F\cap M\). Use the
germ at \(F\) of
\begin{equation}\label{eq:schubert}
     L\subset F',\qquad \dim(F'\cap M)\ge2 .
\end{equation}
It is smooth of dimension two. In \(L^\perp/L\) it is the divisor
of Lagrangian planes meeting a fixed plane, at a point where the
intersection has dimension one. Its tangent space is
\begin{equation}\label{eq:allowed}
 \mathcal D_A=a\odot L^\circ,\qquad
             ka=(F\cap M)^\circ,\qquad
             u\odot v=uv^t+vu^t .
\end{equation}
Here \({}^\circ\) denotes annihilator in \(F^\vee\). Indeed the
first condition kills \(L\) and the tangent equation of the
determinant in the quotient says that the form vanishes on
\(\Sym^2(F\cap M)\).

\smallskip\noindent
\emph{Type (II).} Choose a two-plane \(P\subset F^\vee\). In the graph
chart use the matrices \(xx^t\) with \(x\in P\), taking \(x\)
as parameter. The allowed set \(\mathcal D_A\) is this rank-one
cone including its vertex. The parameter map is finite onto the
cone, the quotient by simultaneous change of sign.

\smallskip\noindent
The same definitions apply to \(B\). In a neighbourhood of a point
\((A,z,B)\in W\), restrict the periods to the two chosen germs and
keep the three relative coordinates of \(z\) free. In type (II)
take the inverse image in the parameters. We thus have seven local
variables and the seven equations of the diagonal. We use only
cases with at most one germ of type (II).

\paragraph{Exceptional data.}
For a rational endomorphism \(e\) write \(e^\dagger\) for its
Rosati adjoint. For an infinitesimal polarized deformation with
symmetric matrix \(D\), the condition for \(e\) to preserve the
moving Hodge space to first order is
\begin{equation}\label{eq:endo}
                  (de)D=D(de^\dagger)^t .
\end{equation}
Here \(de\) acts on the Lie algebra. In fact, on \(H^1_{\dR}\)
the action on the Hodge subspace is \((de)^t\) and that on
its quotient is \(de^\dagger\). Differentiating preservation
for \(e\) and transposing gives \eqref{eq:endo}. For polarized
isogenies \(u:A\to B\) of multiplier \(n\), the analogous formula
is \(D_B=(du)D_A(du)^t/n\), as follows by pulling the varying
Hodge spaces back by \(u\).

\begin{proposition}\label{prop:period}
There is an integer \(m\) and a finite list of the following
exceptional data. For all sufficiently large primes, the seven
equations in the indicated period coordinates through order \(m\)
give a local algebra of length at most \(m\), unless one of the
following events occurs.
\begin{enumerate}
\item On a factor, say \(A\), some \(0\ne D\in\mathcal D_A\)
satisfies \eqref{eq:endo} for one of the following endomorphisms
on the list.
\begin{itemize}
\item A self-adjoint rational projector to an elliptic factor,
with bounded denominator.
\item A self-adjoint generator of an order in a totally real
cubic field, with three distinct eigenvalues on \(\Lie A\).
\item A skew-adjoint generator of an order in an imaginary
quadratic field, with eigenspace dimensions one and two on
\(\Lie A\).
\end{itemize}
The latter two types are taken on fixed quasi-finite parameter
spaces over \(U\) of dimensions at most three and two, respectively.
The action of the quadratic order on de Rham cohomology has
two summands of dimension three.
\item For a polarized isogeny \(u:A\to B\) with a multiplier
on the list, some nonzero \(D_A\in\mathcal D_A\) and
\(D_B\in\mathcal D_B\) satisfy
\begin{equation}\label{eq:graph}
                 nD_B=(du)D_A(du)^t .
\end{equation}
\end{enumerate}
A list entry fixes numerical data and a finite-type space of such
homomorphisms. The list is independent of the prime and of all
choices of germs.
\end{proposition}

\begin{proof}
We give details of the finite-order assertion and its passage to
characteristic zero. The method follows
\cite[\S\S2--3, Proposition 3.5]{UY} with the choices of period
subvarieties kept in the parameter space.

\smallskip\noindent
\emph{Finite jets.}
Parametrize points of \(W\), Lagrangian complements and the
indicated flags or planes, with the stated open conditions.
This is a finite-type parameter space over an arithmetic base.
Over the order \(j\) neighbourhood of each centre on \(U\), with
\(j!\) inverted, there is a unique trivialization of de Rham
cohomology equal to the identity at the centre and flat through
degree \(j-1\). In relative \'etale coordinates based at the
centre this is a calculation in truncated power series. Starting
with the identity, the first residual term of degree \(r<j\)
in the equation for a flat frame is a closed matrix of homogeneous
one-forms by integrability. Contract it with the Euler field and
divide by \(r+1\) to obtain a primitive. Subtract this from the
frame in degree \(r+1\). Uniqueness follows by differentiation.
The result is symplectic, algebraic in the centre and functorial
under restriction. The Hodge graph map has invertible linear part,
so one can invert it through the same order.

One may now substitute the type (I) parametrizations or the
type (II) matrices, keeping arbitrary relative \'etale coordinates
on \(\mathcal X/U\). Form the quotient by the incidence equations
and by the \((j+1)\)-st power of the parameter maximal ideal.
Its length is the dimension of the cokernel of a matrix of
coefficients, using all monomial multiples through order \(j\).
Thus the locus \(E_j\) of length greater than \(j\) is closed
on the parameter space, and these loci are independent of
auxiliary local coordinates. A quotient of length at most \(j\)
at this order remains of that length for any full lift. Indeed
its \(j\)-th maximal ideal power is zero, so the \(j\)-th and
\((j+1)\)-st powers in the lifted quotient agree, and Nakayama's
lemma applies.

\smallskip\noindent
\emph{A complex analytic germ.}
Over \(\CC\) the \(E_j\) decrease and stabilize by Noetherianity.
At each point of the stable locus the analytic intersection has
positive dimension, since a zero-dimensional analytic local ring
has bounded lengths of all its truncations. Its projection to
\(U\times U\) has positive dimension too, by finiteness in \(z\)
and of the sign quotients. In the compact dual the two period
conditions have algebraic closures of dimension two each.
The analytic period maps are local inverses of uniformization,
up to constant symplectic changes of frame.

If both projections of an irreducible positive-dimensional
germ vary, intersect the uniformization graph with the product
of these compact-dual varieties and \(W_0\). By
Corollary~\ref{cor:incidence} the dimension of this algebraic
product is at most \(2+2+8=12=\dim(U\times U)\).
A positive-dimensional component containing the germ is atypical
in the sense of \cite[Theorem 1.1]{MPT}. Its moduli projection is
contained in a proper weakly special subvariety. If just one
projection varies, use the single uniformization with the other
point fixed and the corresponding fibre of \(W_0\).
Now the dimension is at most \(2+4=6=\dim U\), giving the same
conclusion on the varying factor. This also applies if the fixed
point is transcendental.

\smallskip\noindent
\emph{The alternatives.}
A positive-dimensional proper weakly special subvariety of \(U\)
is contained in a proper special one, by the description by adjoint
factors \cite[Theorem 2.1]{Flows} and simplicity of
\(\mathrm{PSp}_6\). In the product with both projections varying,
either a projection lies in a proper special subvariety or we
obtain a polarized isogeny correspondence. Indeed, take a defining Shimura subdatum for the weakly
special locus. If a projection of the subdatum is proper on the
domains, it gives the first alternative. Otherwise its adjoint
image projects onto both adjoint factors, so it either
has the whole adjoint product or is the graph of an isomorphism,
by simplicity. In the whole product the only proper weakly special
slices have a constant projection. In the graph case, type \(C_3\)
has no diagram automorphisms. The rational adjoint isomorphism is
induced by a rational symplectic similitude, since the central
kernel from \(\mathrm{GSp}_6\) is \(\mathbf G_m\).
The compatible domains give a positive multiplier. Clearing
denominators gives the asserted polarized isogeny along the germ.

For a proper special projection, take the generic abelian
threefold of the corresponding positive-dimensional special
subvariety. If it is not simple it has a rational self-adjoint
elliptic projector. If it is simple, the classification in
\cite[\S2.3]{MZ} gives real cubic or imaginary quadratic
multiplication. Indeed trivial endomorphism algebra gives full
Hodge group, and a sextic CM field gives a point. In the cubic
case the three characters have multiplicity one on the Lie algebra.
In the quadratic case a definite signature also gives a point.
Use an integral primitive generator, of trace zero in the
quadratic case. It can be chosen self-adjoint in the real case
and skew-adjoint in the imaginary case. These Hodge endomorphisms
at a very general point remain Hodge endomorphisms on the chosen
domain of the special subvariety, by the definition via its
generic Mumford--Tate group \cite[\S3]{MO}. Thus they are
available on a local lift of the germ, including at its centre.

For a varying projection take the first nonconstant coefficient
of an analytic arc on this germ, after normalization of a curve
section if necessary. It is in the indicated set of leading terms.
The endomorphism along the arc is flat. Taking the first nonzero
coefficient of the preservation condition gives \eqref{eq:endo}.
In the graph case the two orders are equal and the first
coefficients satisfy \eqref{eq:graph}. The same argument works
after finite base change to select the homomorphisms.

\smallskip\noindent
\emph{Finiteness and transfer.}
For clarity these alternatives can be expressed by countably many
constructible conditions over \(\overline{\QQ}\). Clear denominators
and parametrize homomorphisms by their graphs with fixed Hilbert
polynomials in the product, using the Hilbert schemes and the
group law. These schemes are quasi-finite over the base of abelian
varieties by rigidity. The equations for adjoints, polynomials of
endomorphisms, ranks and leading terms are algebraic. A projector
with denominator \(b\) can be recorded by an endomorphism \(f\)
with \(f=f^\dagger,\ f^2=bf\) and the indicated ranks. Over
\(\CC\) the dimension bounds for the two field types follow
also by differentiating along families. In eigenbases
\eqref{eq:endo} allows only diagonal entries in the cubic case
and only the \(1\)-by-\(2\) cross block in the quadratic case.
Rigidity and characteristic zero give the claimed dimensions
on every reduced component.

Choose a complex point generic over \(\overline{\QQ}\) on each
irreducible component of the stable locus. A constructible condition
over \(\overline{\QQ}\) holding there holds on a dense open.
Induct on the closed remainder. This selects finitely many
conditions covering the stable locus. Fix a stabilization order
\(m\), spread out these data and invert the necessary denominators,
including the discriminants of the orders. The part of \(E_m\)
missed by the finite list has constructible image on the arithmetic
base missing the generic point. This excludes finitely many primes.
The dimensions, quasi-finiteness and rank conditions persist after
the same adjustment. This proves the proposition.
\end{proof}

%% file: surfaces.tex
\section{The surfaces and their local periods}\label{sec:surfaces}

Fix a principally polarized superspecial threefold \(J\) over \(k\).
Write \(\lambda_J\) for its polarization, and use the same convention
with other subscripts. The surface \(S_J\) parametrizes polarized
flags
\begin{equation}\label{eq:flag}
 (J,p\lambda_J)\xrightarrow{r}(D,\eta)
                   \xrightarrow{q}(A,\lambda_A)
\end{equation}
with successive kernels \(\alpha_p^2,\alpha_p\) and
\(\ker\eta\subset D[F]\), where \(F\) here denotes relative
Frobenius. Put \(\varphi=qr\) and let \(\psi:A\to J\) be its
adjoint for the principal polarizations. Thus
\(\psi\varphi=[p]\) and \(\varphi\psi=[p]\).
Use the actual surface before dividing by any automorphism group.
We can give its family a level \(N\) by transport from \(J\)
and a fixed correction of the symplectic multiplier \(p\bmod N\).

We recall the following descriptions from \cite[\S9.4]{LO},
\cite[Propositions 3.7, 3.15, 3.16 and \S4]{KYY},
\cite[Theorems 2.5--2.6 and Corollary 3.4]{Pieper}
and \cite[\S8]{GH}.
\begin{enumerate}
\item The first arrow in \eqref{eq:flag} is parametrized by the
smooth Hermitian curve \(C\) of degree \(p+1\) in the plane of
hyperplanes of \(J[F]\simeq\alpha_p^3\). In suitable coordinates
its equation is \(\sum t_i^{p+1}=0\). The surface is
\(\PP_C(\OO(1)\oplus\OO(-1))\). Its ruling over \(t\in C\)
varies the kernel line of \(q\) in \(\ker\eta\simeq\alpha_p^2\).
\item The negative section \(T\) corresponds to
\(\varphi=F_J\) and is contracted to \(J^{(p)}\). Off \(T\)
the moduli map is unramified. If \(R\) denotes a ruling fibre,
then \(\lambda\cdot R=p-1\), \(T^2=-2(p+1)\) and
\(\lambda\cdot T=0\). In particular
\begin{equation}\label{eq:D}
             \int_{S_J}\lambda^2/4=(p-1)^2(p+1)/2 .
\end{equation}
Indeed \(\lambda\) is numerically
\((p-1)(T+2(p+1)R)\).
\item Off \(T\), the \(a\)-number of \(A\) is one for
\(t\notin C(\FF_{p^2})\), and then \(\varphi\) is the minimal
superspecial cover. On the \(p^3+1\) rational rulings the middle
variety \(D\) is superspecial, and \(q\) is the minimal superspecial
cover when \(a(A)=2\). On each of these rulings the superspecial
targets are exactly the \(p^2+1\) rational kernel lines in the
natural \(\FF_{p^2}\)-structure of \(\ker\eta\).
\end{enumerate}
Here \(a(A)=\dim_k\operatorname{Hom}(\alpha_p,A)\).
A minimal superspecial cover \(f:D_0\to A\) has the universal
property that every isogeny from a superspecial abelian variety to
\(A\) factors uniquely through it \cite[Lemma 2.10]{KYY}.
In contravariant Dieudonn\'e theory take the smallest
superspecial lattice containing that of \(A\)
\cite[Lemma 4.2 and Corollary 4.3]{Yu}. This description gives
the isogeny by quotienting by a finite subgroup on the dual side.
A factorization of the indicated isogenies on \(p\)-divisible
groups suffices, since the denominator in \(f^{-1}\) is a power
of \(p\). Indeed a morphism divisible there by \(p^s\) kills
the \(p^s\)-torsion, so it factors through \([p^s]\) on the
abelian variety. This uses no strict increase of the \(a\)-number
under quotient by the maximal \(\alpha_p\)-subgroup
\cite[Remark 3.17]{KYY}.

Every endomorphism \(e\) of \(A\) lifts to \(D_0\). Apply
the universal property to \((e+[n])f\) for any integer \(n\)
making \(e+[n]\) an isogeny and subtract \([n]\) on \(D_0\).
Only finitely many \(n\) are excluded by the degree polynomial.
Likewise a prime-to-\(p\) polarized isogeny lifts between minimal
covers, with the same multiplier for the pulled-back polarizations. The degree of the lift is
unchanged when the two minimal degrees agree. Adjoint identities
lift as well by conjugation in the isogeny category.

Here are details ensuring that minimality applies to the flags
we use, even over a value with several lifts. Write
\(M_0\subset M_1\subset M_2\) for the contravariant lattices of
\(A,D,J\), and put \(\sigma=-F^2/p\), using crystalline Frobenius.
A superspecial lattice is stable under \(\sigma\), and conversely
stability gives \(FM=VM\), hence maximal \(a\)-number. In a
superspecial frame on \(M_2\) this operator raises the residual
coefficients to the \(p^2\)-th power. The image of \(M_1\)
modulo \(FM_2\) is the line \(t\). Off \(T\) it is already the
image of \(M_0\). If \(t\) is not rational over \(\FF_{p^2}\),
its coordinates are independent over that field
\cite[Lemma 3.9]{KYY}. A lift of \(t\) in \(M_0\) and its first
two \(\sigma\)-iterates thus span modulo \(FM_2\) by the Moore
determinant. Together with their \(F\)-images they span \(M_2\)
modulo \(pM_2=F^2M_2\). This forces every superspecial overmodule
of \(M_0\) to contain \(M_2\). For rational \(t\), \(M_1\)
is itself \(\sigma\)-stable. If \(a(A)=2\), the degree \(p\)
of \(q\) and nonsuperspeciality of \(A\) give minimality. In
this ruling \(M_0\) is superspecial precisely when the line
in \(M_1/M_1^\vee\) defining \(M_0\) is \(\sigma\)-stable,
using the dual for \(\eta\). This recovers the rational line
count in \cite[\S4]{KYY}.

\begin{lemma}\label{lem:plane}
Off \(T\), the germ of \(S_J\) in period coordinates through any
order \(j<p\) is of type (I). The line \(ka\) in
\eqref{eq:allowed} is the Lie algebra of
\(\ker(q^\vee:A\to D^\vee)\), using the principal polarization on
\(A\). At a superspecial value, \(\Lie A\) has a natural Hermitian
form over \(\FF_{p^2}\), the line is rational and isotropic, and
\begin{equation}\label{eq:isoplane}
                 \mathcal D_A=a\odot a^\perp .
\end{equation}
The Hermitian form is respected up to multiplier by prime-to-\(p\)
polarized isogenies of superspecial varieties.
\end{lemma}

\begin{proof}
Write \(H_Z=H^1_{\dR}(Z)\) and \(F_Z=\omega_Z\) for any of the
abelian varieties in the flag. We use the Hodge filtration and
duality as in \cite[Theorem 2.4 and \S4]{ChO}, applying the
covariant functor there to the dual to obtain our contravariant
convention. Set
\[
 M=\psi^*H_J=\ker(\varphi^*:H_A\to H_J),\qquad L=\psi^*F_J .
\]
Both maps on de Rham spaces have rank three. On crystalline
lattices their cokernels have length three and are killed by \(p\).
Thus the inclusion of the image in the kernel is equality. The
multiplier \(p\) gives isotropy, so \(M\) is Lagrangian.
In the lattices
above \(M_0+VM_2=M_1\) off \(T\), where \(V\) in this calculation
is Verschiebung. Indeed \(VM_2=FM_2\subset M_1\) and
\(M_0\ne VM_2\) there, with \(M_0\) of colength one in \(M_1\).
The image of \(M_0\) modulo \(VM_2\) has dimension one.
Consequently \(\varphi^* F_A\) has rank one, by applying \(V\)
to \(M_0\) modulo \(pM_2\), and \(L=pVM_2\bmod pM_0\) has rank
one as well. Thus \(\dim(F_A\cap M)=2\).

These two subbundles \(L,M\) are spanned by horizontal sections
from the constant family \(J\), by functoriality of Gauss--Manin.
Locally choose independent such sections. In the period chart on
the surface they give constant subspaces through order \(j<p\).
Hence the Hodge space satisfies \eqref{eq:schubert} to this order.
Unramifiedness and smoothness of the two-dimensional model imply
equality of truncated germs by the inverse function theorem for
truncated power series.

On a fixed ruling, \(D^\vee\) is constant. Pullback by
\(q^\vee\) gives a horizontal two-plane in \(F_A\), the
annihilator of the Lie algebra of the kernel. Hence the tangent
of the ruling is the square of this kernel line. The only
rank-one direction in \eqref{eq:allowed} is \(kaa^t\), proving
the identification.

At a superspecial \(A\) use a symplectic frame \(e_i,f_i\)
of \(M_0\) with \(Fe_i=f_i,\ Ff_i=-pe_i\), as in
\cite[Lemma 6.1]{LO} and \cite[\S3.1]{Pieper}, dividing the
pairing for the multiple \(p\lambda_A\) by \(p\).
Modulo \(p\), the \(f_i\) span \(F_A\), and the \(e_i\) project
to a basis of \(\Lie A\). Use subscripts for coefficient vectors.
In this frame \(M=pM_2/pM_0\) is a Lagrangian with projection
\(ka\) to \(\Lie A\), so
\[
      M=k(e_a+f_c)+\{f_b:a^tb=0\}
\]
for a vector \(c\). It is stable under \(F\) and under the
\(p^2\)-power operation, since \(-F^2/p\) stabilizes both
superspecial lattices. Thus \(a\) can be chosen over \(\FF_{p^2}\)
and \(a^{(p)t}a=0\). Also \(L=FM=k f_{a^{(p)}}\), giving
\eqref{eq:isoplane} for the Hermitian form
\((u,v)=u^{(p)t}v\). The form is intrinsic in the sense needed
here. A map induced by a homomorphism has diagonal
blocks \(P,P^{(p)}\) in these frames by commutation with \(F\).
Moreover \(P\) is over \(\FF_{p^2}\) by commutation on the
lattices with \(-F^2/p\). Compatibility with the pairings gives the
Hermitian similitude property on the quotient and on the dual
Lie map for a polarized isogeny. For an endomorphism the same
calculation gives \(d(e^\dagger)=(de)^{(p)t}\).
\end{proof}

\begin{lemma}\label{lem:lifts}
For a fixed supersingular \(A\), the numbers of points above it
off the contracted sections on all \(S_J\), forgetting levels,
are bounded as follows.
\[
\begin{array}{c|ccc}
  a(A)&1&2&3\\ \hline
  \text{upper bound}& O(1)&O(p^2)&O(p^5)
\end{array}
\]
For \(a(A)=3\) and a fixed line \(ka\) the bound is \(O(p^2)\).
A contracted section above \(A\) is possible only for
\(J^{(p)}\simeq A\).
\end{lemma}
\begin{proof}
For \(a(A)=1\) the minimal cover determines \(J,\varphi\)
with its polarization, and \(M_1=M_0+VM_2\) determines the
intermediate quotient. For \(a(A)=2\) the minimal cover
determines \(D,q,\eta\). At a superspecial point a choice of
\(ka\) likewise determines \(D,q,\eta\), since the kernel of
\(q^\vee\) is the unique \(\alpha_p\) with the given Lie line.
Indeed \(A[F]\simeq\alpha_p^3\), and every homomorphism
\(\alpha_p\to\alpha_p^3\) is a column of scalars, determined by
its differential. There are \(p^3+1\) possible rational isotropic
lines by the Hermitian count \cite[Lemma 3.8]{KYY}.

In the latter two cases \(D\) is superspecial. The map
\(r:J\to D\) factors the relative Frobenius of \(J\), and the
remaining map \(q_0:D\to J^{(p)}\) is the value of \(q\)
on the contracted section of this ruling. Hence it is given by
one of \(p^2+1\) rational lines of \(\ker\eta\). It recovers
\(J\) up to isomorphism and \(r\) from \(q_0r=F_J\), since a
map of abelian varieties with image in a finite group is zero.
The choices of identifications of principally polarized source
and target have bounded order. This proves the bounds.
\end{proof}

%% file: discard.tex
\section{Removing the exceptional directions}\label{sec:discard}

We now choose the pairs of indices. Include the multiplier one and
the integral elliptic projectors in the finite lists of
Proposition~\ref{prop:period}, whether or not they occurred there.

\begin{lemma}\label{lem:bounded}
For each fixed endomorphism type on that list, only \(O(p^4)\)
principally polarized superspecial indices carry such an
endomorphism. The same holds if we retain just its polynomial
identities, Rosati symmetry, denominator and characteristic
polynomial, allowing a change of Lie signature.
\end{lemma}
\begin{proof}
Write \(f\) for the integral endomorphism after clearing
denominators. Its graph has a fixed Hilbert polynomial for the
external product of the two double theta bundles. Indeed the
restriction to the graph corresponds, relative to the principal
polarization, to \(2(1+f^\dagger f)\). Its Euler characteristic
is the positive square root of the degree of this polarization,
by Riemann--Roch, and the degree is determined by the characteristic
polynomial since \(f^\dagger=\pm f\). The characteristic
polynomial can be fixed by the degrees of \(j-f\) for seven
distinct integers \(j\), interpreted by the polynomial degree
function \cite[Chapter I, Theorem 10.9, Proposition 10.20 and
Theorem 11.1]{AV}. Thus these data use fixed finite-type quasi-finite
spaces over \(U\), as in the proof of Proposition~\ref{prop:period}.

In characteristic zero their dimensions are at most four. A
projector gives a splitting of the tangent directions into blocks
of sizes one and two. The cubic type has dimension at most three
and the quadratic type at most two by \eqref{eq:endo}, including
the definite case of dimension zero. Apply Lemma~\ref{lem:hasse}.
The same estimate applies to the Frobenius twists of the indices.
\end{proof}

\begin{lemma}\label{lem:removeone}
Outside \(O(p^5)\) indices \(J\) there is no endomorphism
exception in Proposition~\ref{prop:period} on \(S_J\), with type
(I) at every point off \(T\) and type (II) with \emph{any}
plane at \(J^{(p)}\). For such indices every decomposable value
on \(S_J\) is superspecial and off \(T\).
\end{lemma}
\begin{proof}
First discard the indices in Lemma~\ref{lem:bounded}, including
those whose Frobenius twists occur there. This suffices at the
contracted point. It also suffices at \(a(A)=1\), since the
endomorphism lifts to \(J\) by minimality in \eqref{eq:flag}.
The lift has the same characteristic polynomial and adjoint
identity by the multiplier relation.

Suppose \(a(A)=2\). A self-adjoint integral endomorphism \(f\)
on the list, including a cleared projector, lifts by minimality
to \(D\) in \eqref{eq:flag}. The lift \(f_D\) satisfies
\(\eta f_D=f_D^\vee\eta\), so it preserves \(\ker\eta\) and
acts there self-adjointly for its perfect alternating polarization
pairing. On \(\alpha_p^2\) this is a two-dimensional alternating
space, by Cartier duality for \(\alpha_p\). A self-adjoint
matrix on such a space in odd characteristic is scalar. Consequently
\(f_D\) descends through the line giving \(D\to J^{(p)}\).
The descended endomorphism still has the adjoint identity and
the same characteristic polynomial. This was excluded.

For the imaginary quadratic case the prime is unramified in the
fixed order. If it splits, the two factors of the \(p\)-divisible
group would have height three each and slope \(1/2\), impossible
by integrality of dimension. The heights equal the de Rham block
dimensions, using the two idempotents. In the inert case write the
de Rham space as the sum of its two dual three-dimensional
eigenspaces. The Hodge subspace and the conjugate subspace
\(\im F\) are Lagrangians of the same signature \((1,2)\).
Indeed Frobenius identifies the latter with the Frobenius twist
of the quotient by the Hodge subspace, interchanging the two
characters. In the first summand the two Lagrangians give lines,
and in the second their respective annihilators. Their intersection
has dimension one or three according as the lines differ or agree.
This dimension equals the \(a\)-number, excluding two.

It remains to consider a superspecial value \(A\) off \(T\).
For an exceptional leading term \(D_0\) in \eqref{eq:isoplane},
\eqref{eq:endo} forces \(de\) to preserve \(ka\). For rank one
this follows from the image of \(D_0\). For rank two its image
is \(a^\perp\), stable under \(de\) and \(de^\dagger=\pm de\).
Take the Hermitian perpendicular, using Lemma~\ref{lem:plane}.
Thus the integral multiple \(f\) preserves \(\ker q^\vee\).
If \(f\) is self-adjoint, descend it to \(D^\vee\) and dualize
to obtain \(f_D\) with \(qf_D=fq\). The same argument on
\(\ker\eta\) again gives the forbidden endomorphism on \(J^{(p)}\).

For a skew-adjoint quadratic generator use a count instead.
There are \(O(p^2)\) possibilities for the superspecial \(A\)
with that generator, by Lemma~\ref{lem:hasse} on the dimension-two
space of Proposition~\ref{prop:period}. The eligible rational
Hermitian lines are on the union of a point and a projective
line in the coordinate plane of \(\Lie A\). There are \(O(p)\)
of them since the smooth Hermitian curve has degree \(p+1\).
For each there are \(O(p^2)\) choices by Lemma~\ref{lem:lifts}.
This removes \(O(p^5)\) more indices. Finally any product has
an integral self-adjoint elliptic projector. For \(a(A)=1,2\)
and for the contracted point the argument ruled out such a
projector without a tangent condition.
\end{proof}

We record explicitly the count of pairs linked by isogenies. It is
important to count middle varieties before varying the last
quotient of a ruling.

\begin{lemma}\label{lem:removegraph}
After excluding \(O(p^{11})\) ordered pairs \(J,K\), there is no
isogeny exception in Proposition~\ref{prop:period} with the choices
of germs of Lemma~\ref{lem:removeone}. In addition, if a pair
remaining has a common value \(A\simeq B\) in moduli, then both
values are superspecial and both lifts are off the contracted
sections. We can also require that there be no point of \(W\)
above the two contracted values simultaneously.
\end{lemma}
\begin{proof}
Take the finitely many possible multipliers \(n\), including one,
and assume \(p\nmid n\). From a fixed polarized variety there
are boundedly many polarized targets for this multiplier, since
the kernel is in the fixed \(n\)-torsion. This holds also for
the polarizations \(\eta\) on the middle varieties. Indeed the
kernel is killed by \(n\) for a prime-to-\(p\) isogeny of
multiplier \(n\) between these varieties, by the adjoint relation
away from \(p\). The polarization after quotient is uniquely
determined. A polarized isogeny between the principally polarized
targets preserves the \(a\)-number.

At \(a\)-number one lift to the two minimal covers. The sources
\(J,K\) are then themselves linked by a polarized isogeny of
multiplier \(n\). This costs \(O(p^6)\) pairs by \eqref{eq:mass}.
At \(a\)-number two the same procedure links the middle varieties.
For fixed \(J\) there are \(p^3+1\) rational rulings. Each of
their middle varieties has boundedly many possible partners,
and each partner recovers at most \(p^2+1\) choices of \(K\)
by the line giving its map to \(K^{(p)}\), as in
Lemma~\ref{lem:lifts}. This costs \(O(p^{11})\) pairs. In these
two cases we have discarded every such isogeny.

Now suppose the two values are superspecial. If one is a contracted
value, it is fixed by the index. The possible other values number
\(O(1)\) per such index and each has \(O(p^5)\) lifts, counting
a contracted section once. This again costs \(O(p^{11})\) pairs.
Otherwise assume \eqref{eq:graph} with the two planes
\eqref{eq:isoplane}. For rank one the isogeny carries the line of
the first ruling to that of the second by taking images. For rank
two take the Hermitian perpendicular of the images, using the
similitude property. Thus in both cases it carries \(\ker q_A^\vee\)
to \(\ker q_B^\vee\), with subscripts indicating the respective
last arrows of the flags. It descends to the dual middle varieties.
Dualizing the descent of the adjoint gives an isogeny
\(v:D_A\to D_B\) with \(q_Bv=u q_A\). Its multiplier is
\(n\) for the pulled-back polarizations, so the same rational
ruling count applies.

Finally the contracted values are superspecial. The number of
possible pairs in \(W_0\) is \(O(p^8)\) by
Corollary~\ref{cor:incidence} and Lemma~\ref{lem:hasse}. Each
determines the indices up to isomorphism, so we discard those pairs
as well.
\end{proof}

%% file: pairs.tex
\section{Counting the unwanted points}\label{sec:pairs}

Call the pairs retained by Lemmas~\ref{lem:removeone}
and~\ref{lem:removegraph} admissible. There are \(\asymp p^{12}\)
of them by \eqref{eq:mass}. For each, fix any transported levels
on the two families. A point of their incidence
\eqref{eq:target} is called useful if \(A\) is indecomposable
and \(4z\ne0\). Corollary~\ref{cor:incidence} gives a smooth
double cover at every useful point. The source has genus six by
Riemann--Hurwitz, and is supersingular since its Jacobian is
isogenous to \(A\times B\) by the Prym decomposition
\cite[\S\S2--3]{Mum}.

\begin{lemma}\label{lem:waste}
Over all admissible pairs, the total number of points that are
not useful, counted with local intersection lengths on the flag
surfaces, is \(O(p^{17})\). Each of these points is isolated.
\end{lemma}
\begin{proof}
If \(A\) is a product, then \(B\) is a product. Both are
superspecial values off the contracted sections by
Lemma~\ref{lem:removeone}. If \(4z=0\), then the two values
are isomorphic and Lemma~\ref{lem:removegraph} gives the same
conclusion about superspeciality and the sections. Thus both
period germs are of type (I) by Lemma~\ref{lem:plane}. Their
incidence has local length at most \(m\) by
Proposition~\ref{prop:period}, including the free relative
coordinates of \(z\). The period computation through this order
suffices by the Nakayama argument there.

There are \(O(p^7)\) superspecial pairs of values in the product
case by the dimension-seven bound of Corollary~\ref{cor:incidence}
and Lemma~\ref{lem:hasse}. In the isomorphic case there are
\(O(p^6)\) by \eqref{eq:mass}. Level choices have bounded size
and \(W\to W_0\) has bounded geometric fibres, uniformly since
the map is finite on the fixed arithmetic model. Each pair
of values contributes \(O(p^{10})\) pairs of lifts by
Lemma~\ref{lem:lifts}. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pairs}]
If an admissible pair has no useful point, the intersection
consists of isolated points on a smooth seven-dimensional space.
Its length is the degree of the pulled-back diagonal, since the
seven equations are then a regular sequence at each point. By
Lemma~\ref{lem:degree} and \eqref{eq:D} this gives
\begin{equation}\label{eq:budget}
      480\left(\frac{(p-1)^2(p+1)}2\right)^2
                     =120(p-1)^4(p+1)^2 .
\end{equation}
Lemma~\ref{lem:waste} thus bounds the number of such pairs by
\(O(p^{17}/p^6)=O(p^{11})\). The discarded pairs satisfy the
same bound.
\end{proof}

In particular the existence conclusion for sufficiently large
primes already follows without estimating multiplicities at
contracted values. We next prove the stronger quantitative bound.

%% file: vertex.tex
\section{A local length bound at a contracted section}\label{sec:vertex}

Contract \(T\) on \(S_J\) and denote the resulting surface by
\(\widehat S_J\). Concretely, this is the projective cone over
\(C\) embedded by \(\OO_C(2)\). The complement of the section
opposite to \(T\) is the total space of \(\OO_C(-2)\), with \(T\)
its zero section. The cone is normal, since its affine coordinate
ring is the even subring of the normal homogeneous coordinate
ring of the smooth plane curve. The cone construction uses the
quotient convention for the projective bundle, after twisting it
to \(\PP_C(\OO_C(2)\oplus\OO_C)\). The moduli map with level descends
to the cone. Indeed it is constant along \(T\), and the direct
image of the structure sheaf is the structure sheaf by normality.
To see descent locally, take an affine neighbourhood of the moduli
value and remove from the cone the image of the complement of
its inverse image. The abelian family is then pulled back from
the universal one. The cone is Cohen--Macaulay, being a normal
surface.

\begin{lemma}\label{lem:cone}
At the vertex with value \(A_0=J^{(p)}\), choose linear coordinates
on \(\Lie A_0\) in which the Hermitian curve of ruling directions
has equation \(H(x)=\sum_{i=1}^3 x_i^{p+1}=0\). There is a
presentation of the completed local ring as
\begin{equation}\label{eq:even}
       \left(k[[x_1,x_2,x_3]]/(H)\right)^{\{\pm1\}}
\end{equation}
such that the period matrix of the moduli map, in the centred
graph chart through any fixed order \(j<p\), agrees with \(xx^t\)
through degree \(2j\) in \(x\).
\end{lemma}
\begin{proof}
Consider one ruling with \(D\) fixed. At the point of \(T\)
the composite in \eqref{eq:flag} is \(F_J\). Dualizing the
quotient of \(J[F]\) by \(\ker r\) identifies
\(\ker q^\vee\) there with the annihilator of that hyperplane in
\(J[F]^D\), where the superscript \(D\) denotes Cartier duality.
This group is the Frobenius kernel of \(A_0\) after the principal
identification, since \(J\) is superspecial. The line of
\(\ker q^\vee\) thus runs over the plane Hermitian curve of the
first arrows, in linearly identified coordinates. Here Cartier
duality on powers of \(\alpha_p\) takes matrices to transposes,
using the self-duality of \(\alpha_p\) \cite[\S10.4]{ChO}.
Indeed the pairing \(\sum_{i=0}^{p-1}(xy)^i/i!\) intertwines
multiplication by a scalar on either argument.
Write \(a\) for a local homogeneous lift of this direction on \(C\).

On this ruling, pullback of differentials from the constant
\(D^\vee\) by \(q^\vee\) again gives a horizontal two-plane. It
is constant in the flat frame through order \(j\) in the ruling
parameter, since \(j<p\). Thus the Hodge graph matrices through
this order kill the annihilator of \(a\), so each coefficient is
a multiple of \(aa^t\). Let \(\rho\) send the ruling to this line \(ka\)
on the plane Hermitian curve in \(\PP(\Lie A_0)\). The linear
term is a bundle map
\[
          N_{T/S_J}=\OO_C(-2)\longrightarrow
          \rho^*\OO(-2)\subset \Sym^2(\Lie A_0)\otimes\OO_C ,
\]
where the target line is the square of the tautological line
pulled back by \(\rho\). This bundle map is nonzero. To check this, choose a rational ruling, so that
\(D\) is superspecial. Choose a different rational quotient
\(q':D\to I\) on the same ruling. The superspecial \(I\)
can serve as the contracted value of another flag with the same
middle variety. Indeed factor \(F_D\) through \(q'\) and twist
the remaining map \(I\to D^{(p)}\) by inverse Frobenius. This
gives \(r':I^{(1/p)}\to D\) with kernel \(\alpha_p^2\) and
\(q'r'=F_{I^{(1/p)}}\). The polarization pulls back correctly
by this equality. The original quotient to \(A_0\) is now off
the contracted section, so its derivative along the same ruling is
nonzero by unramifiedness. The parameter on both rulings
is the same projective line of subgroups of \(\ker\eta\).
As the image of \(\rho\) is the plane Hermitian curve, the
nonzero bundle map gives
\(-2(p+1)\le -2(p+1)\deg\rho\), so \(\rho\) has degree one.
Both curves are smooth. We identify them by \(\rho\), and the
displayed bundle map is an isomorphism.

For the higher terms choose a local linear fibre parameter \(s\)
on the total space of \(\OO_C(-2)\). The expansion along \(T\)
of the moduli map in centred period coordinates has the form
\[
             aa^t\sum_{i=1}^j b_i s^i \pmod {s^{j+1}},
       \qquad b_i\in H^0(C,\OO_C(2i-2)),\quad b_1\in k^\times .
\]
Indeed each coefficient is a section of
\(\Sym^2(\Lie A_0)\otimes\OO_C(2i)\) taking values in the
indicated line. The earlier calculation on each ruling proves
this on the reduced curve. The sum defines an invertible formal
change of the fibre coordinate, since its coefficients transform
as indicated and \(b_1\ne0\). It induces a change on the completed
ring of functions \(\prod_{d\ge0}H^0(C,\OO_C(2d))\), which is
\eqref{eq:even} by projective normality of a plane curve. Under
this identification the entries of \(saa^t\) for the new fibre
coordinate are \(x_i x_l\). The terms of fibre order \(j+1\)
have degree at least \(2j+2\), proving the lemma.
\end{proof}

The following local calculation is the reason for using all the
planes in type (II).

\begin{lemma}\label{lem:herm}
Let \(R=k[[x_1,x_2,x_3,y_1,\ldots,y_5]]/(f_1,\ldots,f_7)\)
with all \(f_i\) in the maximal ideal. Suppose that for every
nonzero linear form \(\ell\) in the \(x_i\) the length of
\(R/(\ell)\) is at most \(m<p\). Then
\[
                    \operatorname{length} R/(H)\le pm+m^2 .
\]
\end{lemma}
\begin{proof}
By the height theorem \(R\) is a one-dimensional complete
intersection. For each reduced branch take the valuation \(\nu\)
on its normalization with uniformizer \(s\), and write \(e_\nu\)
for the generic length of \(R\) on that branch. Every such \(\ell\)
is a parameter. The length formula for a parameter on a
Cohen--Macaulay curve gives
\begin{equation}\label{eq:val}
       \sum_\nu e_\nu\nu(\ell)=\operatorname{length}R/(\ell)\le m .
\end{equation}
For example, the length of the cokernel minus that of the
kernel of multiplication by \(\ell\) is additive in exact
sequences and zero on finite-length modules. A prime filtration
therefore reduces the formula to the reduced branches with their
generic lengths. Normalization changes each branch ring by a
finite-length module, and the formula on \(k[[s]]\) is immediate. In particular
\(d_\nu=\min_i\nu(x_i)\) satisfies
\(\sum_\nu e_\nu d_\nu\le m\), and \(\sum_\nu e_\nu\le m\).

On the branch write \(x=s^{d_\nu}(c+O(s))\) with \(c\ne0\).
Set \(\ell_\nu(x)=\sum c_i^p x_i\). Frobenius gives
\[
            H(x)=s^{p d_\nu}
                 \big(\ell_\nu(x)+O(s^{p+d_\nu})\big).
\]
By \eqref{eq:val} even this branch-dependent linear form has
valuation at most \(m\). Hence \(H\) is a parameter with
\(\nu(H)=p d_\nu+\nu(\ell_\nu)\). Sum these equalities with
weights \(e_\nu\) to obtain the bound.
\end{proof}

\begin{proposition}\label{prop:vertex}
For admissible pairs on \(\widehat S_J,\widehat S_K\) all
intersections in \eqref{eq:target} are isolated. The local
length is at most \(m\) away from both vertices and at most
\(pm+m^2\) if one is a vertex.
\end{proposition}
\begin{proof}
Away from the vertices apply the two type (I) models exactly as
in Lemma~\ref{lem:waste}. The two vertices never occur together
by Lemma~\ref{lem:removegraph}. Suppose one occurs, on either side.
Use Lemma~\ref{lem:cone} with \(j=m\) and lift the seven
incidence equations to the full power series ring in the three
\(x_i\) and the other five variables. The latter are two parameters
on the other surface and three relative parameters for \(z\).
The abelian family is smooth, so these relative parameters may
be chosen on the universal space before pulling back.

Use even lifts in \(x\). They exist by averaging, and different
lifts agree through degree \(m\) since \(p+1>m\).
On every plane \(\ell(x)=0\), the first \(m\) orders of these
equations agree with the type (II) model on that plane and the
type (I) model on the other factor. Indeed the period chart and
its inverse can be substituted to this order, by
Lemma~\ref{lem:cone} and the unramified calculation.
Proposition~\ref{prop:period} bounds the length on every such
plane by \(m\), by admissibility and Nakayama's lemma.
Apply Lemma~\ref{lem:herm}. The original completed intersection
ring is the invariant subring of this quotient by \(H\), since
the incidence equations are invariant and averaging is exact.
Its length can only decrease.
\end{proof}

%% file: count.tex
\section{Counting curves}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Work with the two contracted surfaces for each admissible pair.
The degree in \eqref{eq:budget} is unchanged by the projection
formula for the proper birational contractions and their base
changes to the abelian schemes. The ambient seven-dimensional
space is Cohen--Macaulay. By Proposition~\ref{prop:vertex} the
seven equations of the diagonal form a system of parameters
at every intersection point, so the intersection number is
the sum of the local lengths \cite[Tag 0FF7]{Chow}. Summed over admissible pairs it is
\(\gg p^{18}\), since only \(O(p^{11})\) pairs were discarded.
The unwanted points occur away from the vertices, so subtracting
the \(O(p^{17})\) of Lemma~\ref{lem:waste} leaves \(\gg p^{18}\).

Fix an ordered pair of polarized isomorphism classes \(A,B\)
in this sum. It gives boundedly many level choices and values
of \(z\), by finiteness of the incidence projection. Away from
the vertices it accounts for \(O(p^{10})\) length by
Lemma~\ref{lem:lifts} and the bound \(m\). With one vertex
the index on that side is determined by the polarized value.
This gives \(O(p^5)\) choices on the other side, each of length
\(O(p)\). Altogether the contribution is \(O(p^{10})\).
It follows that \(\gg p^8\) distinct pairs of polarized
isomorphism classes are realized by smooth covers.

Each cover determines its pair. A given genus-six source has
boundedly many such covers up to isomorphism, because each is
determined by its involution. The orders of automorphism groups
of smooth curves of fixed genus at least two are bounded uniformly,
for instance by finiteness of the inertia over the finite-type
stack of stable curves \cite{DM}. This proves the theorem.
\end{proof}

\paragraph{Effectivity.}
The stabilization of the period tests and the extraction of
endomorphism and isogeny data in Proposition~\ref{prop:period}
are not effective here. Checking an initial range of primes
would not bridge this gap. The proof also gives no specified
field of definition for the resulting covers beyond the algebraic
closure.

\paragraph{Provenance.}
OpenAI Codex developed the arguments, wrote the manuscript and
prepared the accompanying computations under the direction of
the contributor. The code checks the fourth-order expansion on
three examples and the Hermitian line counts at four primes. No human checking or understanding, independent
refereeing or formal verification is claimed.